\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Time-space lower bounds for satisfiability beyond the alternation-trading limit at space n\textasciicircum(1/4), n\textasciicircum(1/2) and n\textasciicircum(3/4)},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}

\newcommand{\DTISP}{\mathrm{DTISP}}
\newcommand{\NTIME}{\mathrm{NTIME}}
\newcommand{\SAT}{\mathrm{SAT}}
\newcommand{\der}{\Vdash}
\newcommand{\rbar}{\bar\rho}
\newcommand{\eps}{\varepsilon}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cK}{\mathcal{L}}
\newcommand{\Hid}{\mathrm{Hid}}
\newcommand{\enc}[1]{\langle #1\rangle}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HID}{\mathtt{HID}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\polylog}{\mathrm{polylog}}
\newcommand{\hyp}{\mathrm{(H)}}

\title{Time-space lower bounds for satisfiability\\ beyond the alternation-trading limit\\ at space $n^{1/4}$, $n^{1/2}$ and $n^{3/4}$}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For deterministic algorithms with time $n^c$ and space $n^\eps$, Buss and Williams computed the largest $c$ for which an alternation-trading proof shows that satisfiability has no such algorithm; at $\eps=1/4$, $1/2$, $3/4$ their values are $1.552$, $1.340$, $1.157$ (rounded down). We prove that on random-access machines satisfiability is not decidable in time $O(n^{1.565})$ and space $O(n^{1/4})$, nor in time $O(n^{1.346})$ and space $O(n^{1/2})$, nor in time $O(n^{1.158})$ and space $O(n^{3/4})$. The proof extends to a prescribed space exponent the input-hiding step of a recent proof for space $n^{\eps}$ with an unspecified small $\eps$. We add a space coordinate to the four-rule system of that proof, show for all $c>1$ and $0<\eps<1$ that a derivation with root time below $1/c$ separates nondeterministic linear time from time $n^c$ and space $n^\eps$, and give three derivations, verified by computer in exact arithmetic.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on time-space lower bounds for satisfiability.}}

\section{Introduction}

A random-access machine (RAM) reads a bit of its input, at a position that it computes, in one step. If it may store only $n^\eps$ bits for some $\eps<1$, lower bounds on the time it needs to decide satisfiability can be proved. Throughout, $\DTISP(n^c,n^\eps)$ is the class of languages decided by deterministic RAMs in time $O(n^c)$ and space $O(n^\eps)$, where space is counted in bits and the read-only input is not counted; $\NTIME(n)$ is nondeterministic linear time on RAMs; and $\SAT$ is the satisfiability problem for formulas in conjunctive normal form. The machines have words of $O(\log n)$ bits and unit-cost arithmetic that includes multiplication and division; Section~\ref{sec:prelim} has the definitions.

Lower bounds of the form $\SAT\notin\DTISP(n^c,n^\eps)$ are surveyed by van Melkebeek~\cite{vM07}. Their proofs follow a method that Williams formalized under the name of alternation-trading proofs~\cite{Wil13}. Buss and Williams~\cite{BW15} analyzed how far the method reaches. For space $n^{o(1)}$ they proved that the exponent $2\cos(\pi/7)$ of Williams is optimal for alternation-trading proofs. For $0<\eps<1$ they ran a computer search over alternation-trading proofs and tabulated, with five digits, the maximum value of $c$ for which such a proof shows $\SAT\notin\DTISP(n^c,n^\eps)$: the values are $1.55242$ at $\eps=0.25$, $1.34070$ at $\eps=0.5$ and $1.15765$ at $\eps=0.75$, and in each case the search proved that there is no alternation-trading proof for the next value of $c$ \cite[Figures~8.2 and~8.3]{BW15}. In~\cite{BW15} the class $\DTISP(n^c,n^\eps)$ allows factors $n^{o(1)}$ in time and space.

In December 2026 the note~\cite{Cl26} passed $2\cos(\pi/7)$: for every $c<c^*=1.90879\ldots$ there is $\eps>0$ such that no deterministic RAM solves $\SAT$ in time $n^c$ and space $n^\eps$ \cite[Theorem~1.1]{Cl26}. It enlarges the method by one step, which pads the input of a computation with zeros and hides each input bit at a pseudorandom place among them, and it writes the enlarged method as a system of four rules on exponents \cite[Definition~11.1]{Cl26}. The exponent $\eps$ is not computed there. This note carries input hiding to a prescribed space exponent and obtains exponents above the values of~\cite{BW15} at $\eps=1/4$, $1/2$ and $3/4$.

\begin{theorem}\label{thm:main}
For the random-access machines of Section~\ref{sec:machines},
\[
\SAT\notin\DTISP(n^{1.565},n^{1/4}),\qquad \SAT\notin\DTISP(n^{1.346},n^{1/2}),\qquad \SAT\notin\DTISP(n^{1.158},n^{3/4}).
\]
More precisely, $\SAT\notin\DTISP(n^{c},n^{\eps})$ for all reals $c\ge0$ and $\eps\ge0$ that satisfy one of
\[
\Bigl(c<\tfrac{15651}{10000},\ \eps<\tfrac{100}{399}\Bigr),\qquad \Bigl(c<\tfrac{13461}{10000},\ \eps<\tfrac{400}{799}\Bigr),\qquad \Bigl(c<\tfrac{11581}{10000},\ \eps<\tfrac{792}{1055}\Bigr).
\]
\end{theorem}

The fractions in the second part are the parameters $(c',\eps')$ of the three derivations, chosen slightly above $(1.565,1/4)$, $(1.346,1/2)$ and $(1.158,3/4)$. The proof applies Theorem~\ref{thm:transfer} below to three derivations in a system of rules; the derivations were found and verified by computer, in exact rational arithmetic (see the section `Computations').

\paragraph{Scope.} Theorem~\ref{thm:main} is about deterministic RAMs with words of $O(\log n)$ bits, a read-only input and space counted in bits; $\DTISP(n^c,n^\eps)$ means time $O(n^c)$ and space $O(n^\eps)$, and the three bounds also hold with factors $n^{o(1)}$ in time and space, by the second part of the theorem: such a class at $(c,\eps)$ lies in $\DTISP(n^{c+\delta},n^{\eps+\delta})$ for every $\delta>0$. The three exponents exceed the values $1.55242$, $1.34070$, $1.15765$ of~\cite{BW15} by $0.0125$, $0.0053$ and $0.0003$ (rounded down). For other space exponents the theorem gives only its second part, which follows from Theorem~\ref{thm:transfer} at the parameters $(c',\eps')$ of the three derivations and inclusion of classes; this does not give the largest $c$ for which a derivation exists at a given $\eps$, and it gives nothing for $\eps\ge792/1055$. Theorems~\ref{thm:sound} and~\ref{thm:transfer} hold for all $c>1$ and $0<\eps<1$, but each has a derivation as its hypothesis, and this note supplies derivations at three parameter pairs only.

\paragraph{The rule system.} The following system adds a sixth coordinate, the space exponent $s$, to the system with hiding of \cite[Definition~11.1]{Cl26}. Its informal meaning, for a large parameter $t$, is this. A state $(u,v,b,a,\rho,s)$ stands for $t^u$ strings of length $t^b$, each the input of $t^v$ deterministic computations of time $t^a$ and space $t^s$ that start from given configurations; in every set of $t^\rho$ consecutive steps a computation reads at most $t^s$ distinct bits of its string. The statement $\sigma\der\tau$ means that the results of all these computations can be verified in nondeterministic time $t^\tau$, up to factors $t^{o(1)}$; Section~\ref{sec:sound} makes this precise. Execution is direct simulation. Subdivision is the speed-up step of alternation-trading proofs: a verifier guesses $t^\omega$ intermediate configurations of each computation and verifies the $t^\omega$ pieces between them. Input removal guesses the at most $t^s$ bits that a computation reads. Slowdown applies the hypothesis $\NTIME(n)\subseteq\DTISP(n^c,n^\eps)$ to the task of checking a group of computations: a deterministic machine of time $n^c$ and space $n^\eps$ does it on inputs of length $n=t^{\tau_1}$, where $t^{\tau_1}$ bounds the cost of verifying one computation (the first premise), and its run becomes a computation of the second premise. The input hiding is inside Slowdown: the strings of a group, of total length $t^L$, are spread over an input of length $t^{\tau_1}$, one bit in each block of $t^{\tau_1-L}$ positions. By Lemma~\ref{lem:hash} below, a machine whose configurations have $t^{\eps\tau_1}$ bits then needs about $t^{\tau_1-L+\eps\tau_1}$ steps to find $t^{\eps\tau_1}$ of the hidden bits; when $L\le\eps\tau_1$ the strings have at most $t^{\eps\tau_1}$ bits in all, and the bound holds for the whole run of $t^{c\tau_1}$ steps. The number $\rbar(L,\tau_1)$ below is this window exponent. The optimality results of~\cite{BW15} concern proofs built from speed-up and slowdown steps without hiding, so they do not apply to this system.

\begin{definition}\label{def:system}
Fix reals $c>1$ and $0\le\eps<1$. A \emph{state} is a tuple $\sigma=(u,v,b,a,\rho,s)$ of nonnegative reals with $s\le\rho\le a$, and with $\rho=a$ whenever $b\le s$. For reals $\tau\ge L\ge0$ put
\[
\rbar(L,\tau)=\begin{cases} c\tau & \text{if } L\le\eps\tau,\\ \min(c\tau,\ \tau-L+\eps\tau) & \text{if } L>\eps\tau.\end{cases}
\]
The relation $\sigma\der\tau$ between states $\sigma=(u,v,b,a,\rho,s)$ and reals $\tau$ is the smallest relation closed under the following four rules.
\begin{description}[leftmargin=1.5em,itemsep=1pt,topsep=3pt]
\item[Execution.] $\sigma\der\tau$ for every real $\tau\ge u+v+a$.
\item[Subdivision.] If $0\le\omega\le a-s$ and $(u,\,v+\omega,\,b,\,a-\omega,\,\min(\rho,a-\omega),\,s)\der\tau$, then $\sigma\der\tau$.
\item[Input removal.] If $\rho=a$ and $(u+v,\,0,\,s,\,a,\,a,\,s)\der\tau$, then $\sigma\der\tau$.
\item[Slowdown.] Let $u_1\ge0$, $L$ and $\tau_1$ be reals with $\tau_1\ge L\ge\max(b,s)$ and $u_1+L\ge u+\max(b,v+s)$. If $(0,0,b,a,\rho,s)\der\tau_1$ and $(u_1,\,0,\,L,\,c\tau_1,\,\rbar(L,\tau_1),\,\eps\tau_1)\der\tau$, then $\sigma\der\tau$.
\end{description}
We write $\sigma_0=(0,0,0,1,1,\eps/c)$.
\end{definition}

So $\sigma\der\tau$ holds exactly when it has a finite derivation tree built from the four rules. Every premise of a rule is a state when its conclusion is one: in Subdivision $s\le\min(\rho,a-\omega)$ because $\omega\le a-s$, and $b\le s$ gives $\rho=a$, hence $\min(\rho,a-\omega)=a-\omega$; in Input removal the premise has $b=s$ and $\rho=a$; in Slowdown the first premise has the last four coordinates of $\sigma$, and the second premise has $\eps\tau_1\le\rbar(L,\tau_1)\le c\tau_1$ because $\tau_1\ge L$ and $\eps<1<c$, and $L\le\eps\tau_1$ gives $\rbar(L,\tau_1)=c\tau_1$. For $\eps=0$ the states with $s=0$ and the four rules on them are the system with hiding of \cite[Definition~11.1]{Cl26}: there $\rbar(L,\tau)$ is $c\tau$ for $L=0$ and $\tau-L$ for $L>0$.

\begin{theorem}[soundness]\label{thm:sound}
Let $c>1$ and $0<\eps<1$ be reals. If $\sigma_0\der\tau$ for some real $\tau<1/c$ in the system with parameters $c$ and $\eps$, then $\NTIME(n)\not\subseteq\DTISP(n^c,n^\eps)$.
\end{theorem}

\begin{theorem}[transfer to satisfiability]\label{thm:transfer}
Let $c>1$ and $0<\eps<1$ be reals. Suppose that there are reals $c'>c$ and $\eps'$ with $\eps<\eps'<1$, and a real $\tau'<1/c'$, such that $(0,0,0,1,1,\eps'/c')\der\tau'$ in the system with parameters $c'$ and $\eps'$. Then $\SAT\notin\DTISP(n^c,n^\eps)$.
\end{theorem}

\paragraph{Idea of the proof.} Theorem~\ref{thm:sound} is proved by reading each statement $\sigma\der\tau$ as a statement about machines, as above, and showing that every rule preserves it if $\NTIME(n)\subseteq\DTISP(n^c,n^\eps)$; a diagonal argument then refutes the reading of $\sigma_0\der\tau$ for $\tau<1/c$. The input is hidden in the Slowdown rule. There the assumed machine is run on a padded copy of a string $X$, in which every block of $B$ positions holds one bit of $X$ at an offset given by a polynomial of degree less than $S$ over $\Z/p\Z$ and zeros elsewhere. If $2^{S}$ is at least twice the number of configurations of the machine, a union bound over configurations and over sets of $S$ steps shows that for some polynomial no run of $SB/44$ steps, from whatever configuration it starts, finds $S$ hidden bits (Lemma~\ref{lem:hash}). With configurations of $n^\eps$ bits, $S$ is a power of the input length, so the polynomial is too expensive to evaluate at every read, and a guessed polynomial (a \emph{seed}, Section~\ref{sec:sound}) may be a bad one. We make an evaluation a unit-cost instruction whose answers are guessed and later checked all at once by fast multipoint evaluation (Lemma~\ref{lem:mp}), and we let the slowed machine count the hidden bits it finds in each window of steps and reject when there are too many, so that every guessed polynomial gives a valid sub-problem.

\paragraph{What is new, and the order of the proof.} Relative to~\cite{Cl26}, the new steps are the space coordinate, the $\HID$ instruction whose answers are guessed and verified in one batch by multipoint evaluation, and the cache that makes every guessed polynomial give a valid sub-problem. Lemma~\ref{lem:closure} justifies the certificate format; Lemma~\ref{lem:nql} gives Theorem~\ref{thm:transfer} from Theorem~\ref{thm:sound}; Lemmas~\ref{lem:lower}--\ref{lem:slow} (with Lemma~\ref{lem:mp} in Lemma~\ref{lem:exec} and Lemma~\ref{lem:hash} in Lemma~\ref{lem:slow}) give Proposition~\ref{prop:induct}, which with a diagonal argument proves Theorem~\ref{thm:sound}.

\paragraph{Credit and priority.} The four rules, input hiding and slowdowns that distribute claims among many universal statements are from~\cite{Cl26} (posted 22 December 2026), which treats space $n^\eps$ for some $\eps>0$ that is not computed. Its hiding device, namely a polynomial family that is $S$-wise independent, a union bound over $S$-element sets of queries, and a seed that is guessed along with the checkpoints, is \cite[Lemma~8.1 and Sections~3.2--3.3]{Cl26}; Lemma~\ref{lem:hash} adapts it. The passage from $\NTIME(n)$ to $\SAT$ is \cite[Theorem~3.1 and Corollary~3.2]{Wil13}, stated there for space $t^{o(1)}$; in~\cite{Cl26} the lower bound is stated for $\SAT$ directly, through local reductions \cite[Section~6.2, Lemma~6.3 and Appendix~B.1]{Cl26}. Theorem~\ref{thm:transfer} is this passage for the present system. Williams and Xi~\cite{WX26} (18 December 2026) prove a bound for linear-time Merlin--Arthur protocols against time $n^{2+\delta}$ and space $n^{\delta}$, a different class. To our knowledge, the bounds of Theorem~\ref{thm:main} and the soundness of an input-hiding rule system at a prescribed space exponent (Theorem~\ref{thm:sound}) have not been stated before.

\section{Preliminaries}\label{sec:prelim}

We write $\log$ for $\log_2$ and $[k]=\{0,1,\dots,k-1\}$.

\subsection{Machines}\label{sec:machines}

A \emph{random-access machine} (RAM) is a finite program. On inputs of length $n$ it has the \emph{word length} $w(n)=\kappa\lceil\log(n+2)\rceil$, where $\kappa\ge1$ is an integer constant of the machine, and registers $R_0,R_1,R_2,\dots$, each holding an integer in $\{0,\dots,2^{w(n)}-1\}$, all $0$ at the start. Its instructions are: load a constant; copy; indirect load and store (with $R_{R_i}$ as source or as target); the operations $+$, $x\mathbin{\dot-}y=\max(x-y,0)$, $\times$ and $\lfloor x/y\rfloor$ (which is $0$ for $y=0$), and bitwise AND, OR and XOR, where the results of $+$ and $\times$ are reduced modulo $2^{w(n)}$; an instruction that reads bit $i$ of the input into a register, where $i$ is the content of a register, with the value $2$ if $i$ is past the end of the input; a jump taken if a register holds $0$; and halt. The input is read-only. \emph{Time} is the number of instructions executed. A \emph{configuration} consists of the number of the current instruction and the list of the nonzero registers. A run \emph{uses space} $z$ if at every step the nonzero registers, listed as pairs (address, content) written in binary, take at most $z$ bits in total. A RAM \emph{accepts} if it halts with $R_0=1$ and \emph{rejects} if it halts with $R_0\ne1$.

A deterministic RAM \emph{decides} a language $A$ in time $T(n)$ and space $Z(n)$ if on every input $x$ of length $n\ge1$ it halts within $T(n)$ steps, uses space $Z(n)$, and accepts exactly when $x\in A$. For reals $c,\eps\ge0$, $\DTISP(n^c,n^\eps)$ is the class of languages decided by some deterministic RAM in time $O(n^c)$ and space $O(n^\eps)$. A \emph{nondeterministic} RAM has in addition an instruction that writes $0$ or $1$, chosen nondeterministically, into a register. $\NTIME(n)$ is the class of languages $A$ for which there are a nondeterministic RAM and a constant $d$ such that on every input $x$ of length $n\ge1$ every run halts within $dn$ steps, and $x\in A$ exactly when some run accepts. $\SAT$ is the set of binary strings that encode satisfiable formulas in conjunctive normal form, in an encoding of the following kind: the index of a variable is written in binary without leading zeros, and each symbol (the two digits, a negation sign, connectives and separators) is a fixed binary word, the words of the two digits having one length.

\subsection{Three closure properties of derivations}

\begin{lemma}\label{lem:closure}
Let $c>1$ and $0\le\eps<1$, let $\sigma=(u,v,b,a,\rho,s)$ be a state, and suppose $\sigma\der\tau$.
\begin{enumerate}[(i)]
\item $\sigma\der\tau'$ for every real $\tau'\ge\tau$.
\item $\lambda\sigma\der\lambda\tau$ for every real $\lambda>0$.
\item $(u+\delta,v,b,a,\rho,s)\der\tau+\delta$ for every real $\delta\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each part is an induction on the derivation of $\sigma\der\tau$, by the last rule. Note that $\lambda\sigma$ and $(u+\delta,v,b,a,\rho,s)$ are states.

(i) Execution: $\tau'\ge\tau\ge u+v+a$. Subdivision and Input removal: the premise holds with $\tau'$ by induction, and the rule gives $\sigma\der\tau'$. Slowdown: the second premise holds with $\tau'$ by induction, the first premise and $u_1,L,\tau_1$ are kept.

(ii) Execution: $\lambda\tau\ge\lambda(u+v+a)$. Subdivision: use $\lambda\omega$; then $0\le\lambda\omega\le\lambda a-\lambda s$ and the premise for $\lambda\sigma$ is $\lambda$ times the premise for $\sigma$, since $\min(\lambda\rho,\lambda a-\lambda\omega)=\lambda\min(\rho,a-\omega)$. Input removal: $\lambda\rho=\lambda a$ and the premise is $\lambda(u+v,0,s,a,a,s)$. Slowdown: use $\lambda u_1$, $\lambda L$, $\lambda\tau_1$. The side conditions are preserved; the first premise is $\lambda(0,0,b,a,\rho,s)\der\lambda\tau_1$; and the second premise is $\lambda$ times the old one because $\rbar(\lambda L,\lambda\tau_1)=\lambda\rbar(L,\tau_1)$: the condition $L\le\eps\tau_1$ is unchanged by scaling, and $c\tau_1$ and $\min(c\tau_1,\tau_1-L+\eps\tau_1)$ scale by $\lambda$.

(iii) Execution: $\tau+\delta\ge(u+\delta)+v+a$. Subdivision: the premise with $u+\delta$ holds with $\tau+\delta$ by induction. Input removal: the premise $(u+v,0,s,a,a,s)\der\tau$ gives $(u+\delta+v,0,s,a,a,s)\der\tau+\delta$ by induction, which is the premise for the shifted state. Slowdown: use $u_1+\delta$, $L$, $\tau_1$. Then $u_1+\delta+L\ge u+\delta+\max(b,v+s)$, the first premise is unchanged, and the second premise $(u_1,0,L,c\tau_1,\rbar(L,\tau_1),\eps\tau_1)\der\tau$ gives the same state with $u_1+\delta$ and time $\tau+\delta$ by induction.
\end{proof}

\subsection{Two cited tools}

\begin{lemma}[local reduction to satisfiability; {\cite[Theorem~3.1]{Wil13}}, {\cite[Lemma~6.3 and Appendix~B.1]{Cl26}}]\label{lem:nql}
For every $A\in\NTIME(n)$ there are an integer $k\ge1$, a map $x\mapsto\varphi_x$ from binary strings to binary strings, and a deterministic RAM $\mathsf{B}$ such that for every $x$ of length $n\ge1$:
\begin{enumerate}[(a)]
\item $x\in A$ if and only if $\varphi_x\in\SAT$;
\item $1\le|\varphi_x|\le n(\log(n+2))^k$;
\item on input $x$, started with a number $j$ in register $R_1$, $\mathsf{B}$ halts within $(\log(n+2))^k$ steps with $|\varphi_x|$ in $R_2$ and bit $j$ of $\varphi_x$ in $R_0$ (the value $2$ if $j\ge|\varphi_x|$).
\end{enumerate}
\end{lemma}

Theorem~3.1 of~\cite{Wil13} states that $\SAT$ is complete for nondeterministic quasi-linear time under reductions computable in quasi-linear time and $O(\log n)$ space in the random-access machine model, each bit of the reduction being computable in $\poly(\log n)$ time; it is attributed there to Cook, Schnorr, Tourlakis, and Fortnow, Lipton, van Melkebeek and Viglas, and the model of~\cite{Wil13} is the RAM `broadly construed'. For RAMs whose unit-cost operations include multiplication and division, as here, the reduction is proved in full in \cite[Lemma~6.3 and Appendix~A]{Cl26}, and \cite[Appendix~B.1]{Cl26} passes to encodings of formulas in which variable indices are written in a fixed base. The machines of~\cite{Cl26} hold natural numbers below $2^w$ without reduction modulo $2^w$ and have two shift operations and an instruction that returns the input length. A nondeterministic machine of Section~\ref{sec:machines} is simulated by one of them with words of $2w(n)$ bits and a constant factor in time (after each $+$ or $\times$, a bitwise AND with $2^{w(n)}-1$), and a deterministic machine of~\cite{Cl26} with words of $O(\log n)$ bits is simulated by one of Section~\ref{sec:machines} with a factor $O(\log n)$ in time (a left shift by repeated doubling and a right shift by division by the power of two so obtained, a shift by at least the word length giving $0$; the input length by binary search with the read instruction). This gives the lemma in the form stated.

\begin{lemma}[multipoint evaluation]\label{lem:mp}
Let $p\ge2$ be an integer, not necessarily prime, let $d,e\ge1$, and let $a_0,\dots,a_{d-1}$ and $x_1,\dots,x_e$ be elements of $\Z/p\Z$. The values $\sum_{k<d}a_kx_i^k$, $1\le i\le e$, can be computed with $O((d+e)\log^3(d+e+1))$ additions, subtractions and multiplications in $\Z/p\Z$, by a RAM that makes $O((d+e)\log^3(d+e+1))$ further steps, each of which moves or addresses at most one element of $\Z/p\Z$.
\end{lemma}

This is the remainder-tree algorithm on top of the polynomial multiplication of Cantor and Kaltofen~\cite{CK91}, which works over every ring. We include the short proof in Appendix~\ref{app:mp} because the modulus $p$ need not be prime here; the bound is cruder than the proof gives. We also use Bertrand's postulate: for every integer $y\ge1$ there is a prime $p$ with $y\le p\le2y$.

\section{Hiding an input from a machine with small memory}\label{sec:hash}

Let $M$ be a deterministic RAM, $H$ a binary string (the \emph{header}), and $m,B\ge1$ integers; put $N=|H|+mB$. For a map $h\colon[m]\to[B]$ and $X\in\{0,1\}^m$ let $Y_h(X)\in\{0,1\}^N$ be the string that consists of $H$ followed by $m$ \emph{blocks} of $B$ bits, where block $i$ (positions $|H|+iB+o$ for $o\in[B]$) holds $X_i$ at the offset $o=h(i)$ and $0$ at every other offset. For example, with $H$ empty, $m=2$, $B=3$, $h(0)=2$, $h(1)=0$ and $X=10$, the string $Y_h(X)$ is $001\,000$, and with $X=11$ it is $001\,100$. The \emph{hidden positions} are $\Hid_h=\{|H|+iB+h(i):i\in[m]\}$, one in each block. Let $\cC$ be a set of configurations of $M$ on inputs of length $N$, and let $T,S\ge1$ be integers. We call $h$ \emph{good} if for every $C\in\cC$ and every $X\in\{0,1\}^m$, the first $T$ steps of the run of $M$ on the input $Y_h(X)$ from the configuration $C$ read fewer than $S$ distinct positions of $\Hid_h$.

\begin{lemma}\label{lem:hash}
Let $K\ge0$ be an integer with $|\cC|\le2^K$, let $p$ be a prime with $p\ge\max(m,B)$, and suppose $S\ge K+1$ and $44\,T\le SB$. Let $a_0,\dots,a_{S-1}$ be independent and uniform in $\Z/p\Z$, let $f(y)=\sum_{k<S}a_ky^k\bmod p\in\{0,\dots,p-1\}$, and let $h(i)=f(i)\bmod B$ for $i\in[m]$. Then $h$ is good with probability greater than $1-2^{-K-2}$.
\end{lemma}

The lemma is modeled on the restriction lemma \cite[Lemma~8.1]{Cl26}, which is stated for decision trees and a polynomial family over a field of characteristic~$2$. Here the family is taken modulo a prime, the runs start from every configuration in $\cC$, and the parameters are explicit: $S=K+1$ and $T=\lfloor SB/44\rfloor$ are used in Appendix~\ref{app:slow}.

\begin{proof}
The union bound cannot range over the unknown strings $X$, so we replace a true run by a run that answers the reads of new positions in blocks with prescribed bits, and take the union bound over the start configuration, the steps of these reads and the prescribed bits. Fix $C\in\cC$, a set $\Delta\subseteq\{1,\dots,T\}$ with $|\Delta|=S$, and $\beta\in\{0,1\}^S$. The \emph{designated run} for $(C,\Delta,\beta)$ is the run of $M$ from $C$ for at most $T$ steps in which a read of a position $\pi$ is answered as follows. If $\pi<|H|$, the answer is bit $\pi$ of $H$; if $\pi\ge N$, it is $2$. Otherwise $\pi$ lies in a block. If $\pi$ has been designated at an earlier step, the answer is its designated bit. If not, and the current step is the $k$-th element of $\Delta$, then $\pi$ becomes designated with the bit $\beta_k$, which is the answer. In the remaining case the answer is $0$. Call $(C,\Delta,\beta)$ \emph{complete} if every step in $\Delta$ occurs in this run and designates a position; then let $q_1,\dots,q_S$ be the designated positions, which are distinct. The designated run and the positions $q_k$ depend on $(C,\Delta,\beta)$ only, not on $h$ or $X$.

\emph{Claim.} If for some $C\in\cC$ and $X$ the run of $M$ on $Y_h(X)$ from $C$ reads at least $S$ distinct positions of $\Hid_h$ in its first $T$ steps, then some complete triple $(C,\Delta,\beta)$ has $q_1,\dots,q_S\in\Hid_h$. To see this, let $\Delta$ be the set of the steps at which the first $S$ distinct hidden positions are read for the first time, and let $\beta_k$ be the bit of $Y_h(X)$ at the position read at the $k$-th of these steps. We show by induction on the steps up to $\max\Delta$ that the true run and the designated run coincide and that the designated positions are the hidden positions read so far at steps of $\Delta$. Consider a read of a position $\pi$ at a step $j\le\max\Delta$. Reads in the header and past the end are answered alike in both runs. If $\pi$ is hidden, it is one of the first $S$ distinct hidden positions, because a hidden position read up to step $\max\Delta$ is among them; so either $j\in\Delta$ is its first read, it is not yet designated, and it is designated with its true bit, or it was designated earlier with its true bit. If $\pi$ lies in a block and is not hidden, its true bit is $0$; it is not designated, and $j\notin\Delta$ because the steps of $\Delta$ read hidden positions, so the designated run answers $0$. Hence the triple is complete and $\{q_1,\dots,q_S\}\subseteq\Hid_h$.

\emph{Probability.} Fix a complete triple. If two of the positions $q_k$ lie in the same block, they are not both hidden. Otherwise they lie in distinct blocks $i_1,\dots,i_S$ at offsets $o_1,\dots,o_S$, and they are all hidden exactly when $f(i_k)\bmod B=o_k$ for every $k$. Since $i_k<m\le p$, the $i_k$ are distinct elements of the field $\Z/p\Z$, the Vandermonde matrix on them is invertible, and so $(f(i_1),\dots,f(i_S))$ is uniform on $(\Z/p\Z)^S$. A uniform element $y$ of $\{0,\dots,p-1\}$ satisfies $y\bmod B=o$ with probability at most $\lceil p/B\rceil/p\le1/B+1/p\le2/B$, as $p\ge B$. So all $q_k$ are hidden with probability at most $(2/B)^S$. There are at most $2^K\binom TS2^S$ triples and $\binom TS\le(eT/S)^S$, so by the claim
\[
\Pr[h\text{ is not good}]\le2^K\Bigl(\frac{eT}{S}\Bigr)^{S}2^S\Bigl(\frac2B\Bigr)^{S}=2^K\Bigl(\frac{4eT}{SB}\Bigr)^{S}\le2^K\Bigl(\frac{e}{11}\Bigr)^{S}<2^{K-2S}\le2^{-K-2},
\]
using $44\,T\le SB$, $e/11<1/4$ and $S\ge K+1$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:transfer} and~\ref{thm:main}}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{thm:transfer} from Theorem~\ref{thm:sound}]
Suppose that a deterministic RAM $M_S$ with machine constant $\kappa_S$ decides $\SAT$ in time $c_SN^c$ and space $c_SN^\eps$ on inputs of length $N\ge1$. Let $A\in\NTIME(n)$, and let $k$, $\varphi_x$ and $\mathsf{B}$ be as in Lemma~\ref{lem:nql}, with $\kappa_B$ the machine constant of $\mathsf{B}$. We describe a deterministic RAM $M_A$ that decides $A$. On an input $x$ of length $n\ge1$ it runs $\mathsf{B}$ once, from $R_1=0$, to obtain $N=|\varphi_x|$, sets the registers that this run wrote back to $0$ as below, and then simulates $M_S$ on the input $\varphi_x$, which is never written down. Register $R_i$ of $M_S$ is kept in register $R_{2i}$ of $M_A$, and the registers of $\mathsf{B}$ and a constant number of auxiliary registers are kept at odd addresses. After each $+$ or $\times$ of $M_S$, $M_A$ applies a bitwise AND with $2^{w_S}-1$, where $w_S=\kappa_S\lceil\log(N+2)\rceil$ is the word length of $M_S$ on inputs of length $N$; after each $+$ or $\times$ of $\mathsf{B}$ it applies a bitwise AND with $2^{w_B}-1$, where $w_B=\kappa_B\lceil\log(n+2)\rceil$ is the word length of $\mathsf{B}$. $M_A$ computes $w_S$ and the mask $2^{w_S}-1$ from $N$ once, in $O(\log(n+2))$ steps. A read of bit $j$ of the input of $M_S$ is answered with $2$ at once if $j\ge N$ (the number $j$ need not fit in a register of $\mathsf{B}$); otherwise it is answered by running $\mathsf{B}$ from $R_1=j$, which is possible because $j<N<2^{w_B}$, as $\mathsf{B}$ leaves $N$ in $R_2$; during this run $M_A$ keeps a list of the addresses that $\mathsf{B}$ writes, and after it $M_A$ sets these registers and the list back to $0$. $M_A$ accepts exactly when $M_S$ does, so it decides $A$ by Lemma~\ref{lem:nql}(a).

\emph{Word length.} We have $N+2\le n(\log(n+2))^k+2\le(n+2)^{k+1}$, so $w_S\le(k+1)\kappa_S\lceil\log(n+2)\rceil$, and the machine constant $\kappa_A=(k+1)\kappa_S+\kappa_B+1$ gives $M_A$ words that hold every number of the simulation, including the doubled addresses.

\emph{Time.} Each step of $M_S$ costs $O(1)$ steps and at most one run of $\mathsf{B}$ with its cleanup, which is $O((\log(n+2))^k)$ steps. The total is $O(N^c(\log(n+2))^k)=O(n^c(\log(n+2))^{kc+k})$.

\emph{Space.} A nonzero register of $M_S$ contributes at least two bits to the space of $M_S$, and doubling its address adds one bit, so the registers of $M_S$ take at most $\frac32c_SN^\eps$ bits in $M_A$. The registers of $\mathsf{B}$ and the list take $O((\log(n+2))^{k+1})$ bits, since a run of $\mathsf{B}$ writes at most $(\log(n+2))^k$ registers of $O(\log n)$ bits. The total is $O(n^\eps(\log(n+2))^{k\eps})+O((\log(n+2))^{k+1})$.

Since $c'>c$ and $\eps'>\eps>0$, these bounds are $O(n^{c'})$ and $O(n^{\eps'})$, so $A\in\DTISP(n^{c'},n^{\eps'})$. As $A$ was arbitrary, $\NTIME(n)\subseteq\DTISP(n^{c'},n^{\eps'})$. This contradicts Theorem~\ref{thm:sound} for the parameters $c'>1$ and $0<\eps'<1$ and the derivation $(0,0,0,1,1,\eps'/c')\der\tau'$ with $\tau'<1/c'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The section `Computations' gives derivations $(0,0,0,1,1,\eps'/c')\der\tau'$ with $\tau'<1/c'$ in the system with parameters $(c',\eps')$ for
\[
(c',\eps')=\bigl(\tfrac{15651}{10000},\tfrac{100}{399}\bigr),\qquad\bigl(\tfrac{13461}{10000},\tfrac{400}{799}\bigr),\qquad\bigl(\tfrac{11581}{10000},\tfrac{792}{1055}\bigr).
\]
Let $c\ge0$ and $\eps\ge0$ with $c<c'$ and $\eps<\eps'$ for one of these pairs, and put $\tilde c=(\max(c,1)+c')/2$ and $\tilde\eps=(\eps+\eps')/2$. Then $1<\tilde c<c'$ and $0<\tilde\eps<\eps'<1$, so Theorem~\ref{thm:transfer} gives $\SAT\notin\DTISP(n^{\tilde c},n^{\tilde\eps})$, and $\DTISP(n^{c},n^{\eps})\subseteq\DTISP(n^{\tilde c},n^{\tilde\eps})$ because $c<\tilde c$ and $\eps<\tilde\eps$. The first part of the theorem is the case $(c,\eps)=(1.565,1/4)$, $(1.346,1/2)$, $(1.158,3/4)$: indeed $1.565<1.5651$, $1.346<1.3461$, $1.158<1.1581$, and $1/4<100/399$, $1/2<400/799$, $3/4<792/1055$.
\end{proof}

\section{Proof of Theorem~\ref{thm:sound}}\label{sec:sound}

Throughout this section and the appendices, $c>1$ and $0<\eps<1$ are fixed, and $\hyp$ denotes the hypothesis $\NTIME(n)\subseteq\DTISP(n^c,n^\eps)$.

\subsection{Seeded computations}

A \emph{seed} is either empty or a tuple $\vartheta=(p;a_0,\dots,a_{d-1})$ of integers with $p\ge2$, $d\ge1$ and $0\le a_k<p$; $d$ is its \emph{length} (the empty seed has length $0$). Put $f_\vartheta(y)=\sum_{k<d}a_ky^k\bmod p\in\{0,\dots,p-1\}$ for integers $y\ge0$, and $f_\vartheta=0$ for the empty seed. A \emph{seeded program} is a RAM program that may also contain the instruction $\HID\ i\ j$, which sets $R_i\leftarrow f_\vartheta(R_j)$ and counts as one step. A word length $w$ is \emph{admissible} for a seeded program $P$ if $w\ge2$ and the number of instructions of $P$ and all numbers that occur in $P$ are less than $2^w$.

A \emph{computation} $\chi=(P,w,C,x,\vartheta)$ consists of a seeded program $P$, an admissible word length $w$, a start configuration $C$ (an instruction number and a finite list of nonzero registers with addresses and contents below $2^w$), a binary string $x$ and a seed $\vartheta$ with $p<2^w$. Its run is the run of $P$ from $C$ with word length $w$, where the read instruction reads $x$. The \emph{size} of a configuration with $r$ nonzero registers is $w(1+2r)$, the length of its encoding with $w$ bits for the instruction number and for each address and content. The \emph{space} of a run is the largest size of its configurations. A run of an ordinary RAM with word length $w$ that uses space $z$ in the sense of Section~\ref{sec:machines} has space at most $w(1+z)$ in this sense, since each nonzero register contributes at least two bits to $z$. A run \emph{reads position $i$} of $x$ at a step if the step executes the read instruction with argument $i<|x|$. A computation \emph{accepts} if it halts with $R_0=1$.

\begin{definition}\label{def:instance}
Let $\sigma=(u,v,b,a,\rho,s)$ be a tuple of nonnegative reals, $\eta>0$ a real and $t\ge2$ an integer. A \emph{$(\sigma,t,\eta)$-instance} $I$ consists of
\begin{itemize}[label=$\bullet$,itemsep=0pt,topsep=2pt]
\item integers $U,V$ with $1\le U\le t^{u+\eta}$ and $1\le V\le t^{v+\eta}$;
\item a seeded program $P$ with at most $t^\eta$ instructions, an admissible word length $w\le t^\eta$, and a seed $\vartheta$ of length at most $t^{s+\eta}$ with $p<2^w$;
\item strings $x_0,\dots,x_{U-1}$ of length at most $t^{b+\eta}$;
\item start configurations $C_{j,k}$ for $j\in[U]$, $k\in[V]$, of size at most $t^{s+\eta}$;
\end{itemize}
such that every computation $\chi_{j,k}=(P,w,C_{j,k},x_j,\vartheta)$ satisfies
\begin{enumerate}[(P1),itemsep=0pt,topsep=2pt]
\item it halts within $t^{a+\eta}$ steps;
\item its space is at most $t^{s+\eta}$;
\item every set of at most $t^{\rho-\eta}$ consecutive steps of its run reads at most $t^{s+\eta}$ distinct positions of $x_j$.
\end{enumerate}
The instance is \emph{good} if every $\chi_{j,k}$ accepts.
\end{definition}

A $(\sigma,t,\eta)$-instance is a $(\sigma,t,\eta'')$-instance for every $\eta''\ge\eta$. Instances are encoded as binary strings $\enc I$ in a fixed format: a self-delimiting header with $t$, $U$, $V$, $w$, the number of instructions, the seed length and the widths of the slots below; then $P$; the seed with $w$ bits per number; $U$ string slots of one width, each with a length field and a string; and $UV$ configuration slots of one width. The slot widths are chosen by whoever writes the encoding and are at most the bounds of the definition plus the length fields. Every field is located by $O(1)$ arithmetic operations on the header data.

\begin{definition}\label{def:real}
For a tuple $\sigma$ of nonnegative reals and a real $\tau\ge0$, the pair $(\sigma,\tau)$ is \emph{realizable} if for every rational $\gamma>0$ there are a real $\eta>0$, a nondeterministic RAM $\cV$ and an integer $t_0$ such that for every $t\ge t_0$ and every $(\sigma,t,\eta)$-instance $I$: on the input $\enc I0^{\lceil t^\gamma\rceil}$, every run of $\cV$ halts within $t^{\tau+\gamma}$ steps, and some run accepts if and only if $I$ is good.
\end{definition}

The padding $0^{\lceil t^\gamma\rceil}$ gives the verifier memory. A RAM on inputs of length $n$ addresses only the registers below $2^{w(n)}$, and an instance can have an encoding of $O(\log t)$ bits, as in the proof of Theorem~\ref{thm:sound} below; without padding a verifier of such an instance would have $\polylog(t)$ registers.

\subsection{Conventions for the machines we build}\label{sec:conv}

The proofs build verifiers and transformed programs. We use the following conventions, in which `large $t$' means $t\ge t_0$ for a $t_0$ that depends on the fixed data of the proof.

\emph{Thresholds.} For a rational $y\ge0$, the numbers $\lceil t^y\rceil$ and $\lfloor t^y\rfloor$ are computed from $t$ by binary search in $\polylog(t)$ steps. Whenever a machine needs a threshold near $t^y$ for a real $y$, we fix a rational in a stated interval; these rationals are constants of the machine.

\emph{Verifiers.} A verifier that witnesses realizability of $(\sigma,\tau)$ for $\gamma$ is given a machine constant $\kappa$ so large that on inputs of length at least $t^\gamma$ it addresses more than $t^{\tau+2\gamma}$ registers and its words are at least one bit longer than those of every machine that it runs with a constant factor in time (so that the doubled addresses below fit); it allocates registers consecutively. It simulates a computation of word length $w$ step by step with its registers in a balanced search tree keyed by address and with numbers of $w$ bits stored in several words, at a cost of $\poly(w,\log t)$ steps per simulated step, provided it is told the answer of each $\HID$ instruction. When a verifier $\cV$ runs another nondeterministic RAM $\cV'$ on a string that it does not write down, it keeps register $R_i$ of $\cV'$ in its register $R_{2i+1}$, reduces the results of $+$ and $\times$ to the word length of $\cV'$ on that string by a bitwise AND, and computes each bit that $\cV'$ reads on demand; this costs $O(1)$ steps per step of $\cV'$ plus the cost of the bits.

\emph{Transformed programs.} Several proofs replace a seeded program $P$ of word length $w$ by a program $\hat P$ that runs $P$ and does bookkeeping. Then $\hat P$ has word length $\hat w=w+O(\log t)$ and $O(|P|)+O(1)$ instructions; instruction $i$ of $P$ becomes a block of instructions of $\hat P$, and a configuration of $P$ is carried over by replacing its instruction number $i$ with the first instruction of block $i$; $\hat P$ keeps the registers of $P$ at their addresses and its own registers at addresses from $2^w$ on, where $2^w$ is a constant of $\hat P$, which is built for the given $w$; after each $+$ or $\times$ of $P$ it applies a bitwise AND with $2^w-1$, so the registers of $P$ change exactly as in the run of $P$ with word length $w$; and it keeps its counters, sets of positions and stored configurations in balanced search trees, at $\polylog(t)$ steps per operation. A start configuration of $P$ is therefore also the $P$-part of a start configuration of $\hat P$, and a configuration of $P$ of size $z$ becomes one of $\hat P$ of size at most $(\hat w/w)\,z$ plus the size of the bookkeeping data.

\emph{Exponents.} In an exponent, $O(\eta)$ stands for $C\eta$ with an absolute constant $C$ (it depends on none of $\sigma$, $\tau$, $\gamma$, $\eta$, $t$). For $w\le t^\eta$ a factor $\poly(w,\log t)$ is at most $t^{O(\eta)}$ for large $t$. The letter $C_1$ denotes an absolute constant, at least $16$ and at least four times every constant hidden in an exponent $O(\eta)$ of the same proof.

\subsection{The rules are sound for machines}

\begin{lemma}[lower bound]\label{lem:lower}
Let $\sigma=(u,v,b,a,\rho,s)$ be a tuple of nonnegative reals with $s\le a$. If $(\sigma,\tau)$ is realizable, then $\tau\ge u+v+s$.
\end{lemma}

\begin{lemma}[Execution]\label{lem:exec}
Let $\sigma$ be a state. If $\tau\ge u+v+a$, then $(\sigma,\tau)$ is realizable.
\end{lemma}

\begin{lemma}[Subdivision]\label{lem:sub}
Let $\sigma$ be a state, $0\le\omega\le a-s$ and $\sigma'=(u,v+\omega,b,a-\omega,\min(\rho,a-\omega),s)$. If $(\sigma',\tau)$ is realizable, then $(\sigma,\tau)$ is realizable.
\end{lemma}

\begin{lemma}[Input removal]\label{lem:ir}
Let $\sigma$ be a state with $\rho=a$ and $\sigma'=(u+v,0,s,a,a,s)$. If $(\sigma',\tau)$ is realizable, then $(\sigma,\tau)$ is realizable.
\end{lemma}

\begin{lemma}[Slowdown]\label{lem:slow}
Assume $\hyp$. Let $\sigma$ be a state, and let $u_1\ge0$, $L$ and $\tau_1$ be reals with $\tau_1\ge L\ge\max(b,s)$ and $u_1+L\ge u+\max(b,v+s)$. Put $\sigma_1=(0,0,b,a,\rho,s)$ and $\sigma_2=(u_1,0,L,c\tau_1,\rbar(L,\tau_1),\eps\tau_1)$. If $(\sigma_1,\tau_1)$ and $(\sigma_2,\tau)$ are realizable, then $(\sigma,\tau)$ is realizable.
\end{lemma}

Lemma~\ref{lem:lower} says that a verifier must read about $t^{u+v+s}$ bits of an instance; it is used only to bound the cost of the guesses of the verifiers in the other proofs. Lemmas~\ref{lem:lower}--\ref{lem:ir} are proved in Appendix~\ref{app:three} and Lemma~\ref{lem:slow} in Appendix~\ref{app:slow}. The proof of Lemma~\ref{lem:exec} uses $s\le a$ (to bound the seed length and the time to read the start configurations), which is why it is stated for states. Only Lemma~\ref{lem:slow} uses $\hyp$.

\begin{proposition}\label{prop:induct}
Assume $\hyp$. If $\sigma$ is a state and $\sigma\der\tau$, then $(\sigma,\tau)$ is realizable.
\end{proposition}

\begin{proof}
By induction on the derivation. The last rule is Execution (Lemma~\ref{lem:exec}), Subdivision (Lemma~\ref{lem:sub}), Input removal (Lemma~\ref{lem:ir}) or Slowdown (Lemma~\ref{lem:slow}, with the induction hypothesis for both premises). Every premise is a state, as noted after Definition~\ref{def:system}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sound}]
Assume $\hyp$ and $\sigma_0\der\tau$ with $\tau<1/c$; we derive a contradiction. By Proposition~\ref{prop:induct}, $(\sigma_0,\tau)$ is realizable, where $\sigma_0=(0,0,0,1,1,\eps/c)$. Choose a rational $\gamma>0$ with $\tau+3\gamma<1/c$, take $\eta$, $\cV_0$ and $t_0$ from Definition~\ref{def:real}, and fix a rational $q\in[\tau+2\gamma,\tau+3\gamma]$. Then $cq<1$ and $\eps q<\eps/c$.

\emph{The language $\cK$.} A nondeterministic RAM $\cN_0$ works as follows on an input $y$ of length $n$. It tries to parse $y$ as $z0^k$, where $z$ is the encoding of an instance; it reads $t$ from the header of $z$, computes $\lceil t^\gamma\rceil$ and rejects if $|z|+\lceil t^\gamma\rceil>n$. Otherwise it runs $\cV_0$ on $z0^{\lceil t^\gamma\rceil}$ for at most $n$ steps, with a constant factor in time as in Section~\ref{sec:conv}, and accepts exactly when $\cV_0$ accepts within these $n$ steps. The whole of $\cN_0$ runs under a clock of $O(n)$ steps and rejects when the clock runs out or a field of $z$ is malformed or too long for the clock. So every run halts within $O(n)$ steps, and the language $\cK$ accepted by $\cN_0$ is in $\NTIME(n)$. By $\hyp$ there are a deterministic RAM $\mathsf{M}_0$ with machine constant $\kappa_{M_0}$ and an integer $c_{M_0}\ge1$ such that $\mathsf{M}_0$ decides $\cK$ in time $c_{M_0}n^c$ and space $c_{M_0}n^\eps$ on inputs of length $n\ge1$.

\emph{The diagonal program.} Let $w(t)=4\kappa_{M_0}\lceil\log(t+2)\rceil+8$. An ordinary RAM program $\mathsf{D}$, run with word length $w(t)$ from a start configuration $C_{\pi,t}$ that holds $t$ in $R_1$ and the description $\pi$ of a program in $R_2,R_3,\dots$, does the following.
\begin{enumerate}[1.,itemsep=0pt,topsep=2pt]
\item It writes the encoding $z$ of the $\sigma_0$-instance $I_{\pi,t}$ with $U=V=1$, the program $\pi$, the word length $w(t)$, the empty seed, the empty string, and the start configuration $C_{\pi,t}$.
\item It computes $n=\max(\lceil t^q\rceil,\,|z|+\lceil t^\gamma\rceil)$.
\item It simulates $\mathsf{M}_0$ on $y=z0^{n-|z|}$. It stores $z$, answers reads of the padding without storing it, and keeps the nonzero registers of $\mathsf{M}_0$ in a balanced search tree, with freed tree nodes reused.
\item It halts with $R_0=1$ if $\mathsf{M}_0$ rejects $y$, and with $R_0=0$ if $\mathsf{M}_0$ accepts $y$.
\end{enumerate}
Let $\pi$ be the description of $\mathsf{D}$ itself; $\mathsf{D}$ uses $\pi$ only as data, so no fixed-point construction is needed. Let $t$ be large and $I^*=I_{\pi,t}$. Its one computation is the run of $\mathsf{D}$ from $C_{\pi,t}$. Here $|z|=O(\log t)$, so $n=\lceil t^q\rceil$, as $q>\gamma$. The run takes at most $c_{M_0}n^c\polylog(t)\le t^{cq}\polylog(t)\le t$ steps, because $cq<1$. Its space is $O(n^\eps w(t))+\polylog(t)\le t^{\eps q}\polylog(t)\le t^{\eps/c}$, because $\eps q<\eps/c$; this uses $\eps>0$. It reads no bit of its string, its program and start configuration have $O(\log t)$ bits, and its word length $w(t)$ is admissible and at most $t^\eta$. So $I^*$ is a $(\sigma_0,t,\eta)$-instance, and $t\ge t_0$.

By Definition~\ref{def:real}, every run of $\cV_0$ on $z0^{\lceil t^\gamma\rceil}$ halts within $t^{\tau+\gamma}<n$ steps, and some run accepts if and only if $I^*$ is good. On $y$, the tests of $\cN_0$ pass and its clock does not run out, since all fields of $z$ have $O(\log t)$ bits. Hence $y\in\cK$ if and only if $I^*$ is good, that is, if and only if the run of $\mathsf{D}$ from $C_{\pi,t}$ accepts. Since $\mathsf{M}_0$ decides $\cK$, $\mathsf{M}_0$ accepts $y$ if and only if that run of $\mathsf{D}$ accepts. But by step~4 that run accepts if and only if $\mathsf{M}_0$ rejects $y$. This contradiction shows that $\hyp$ is false.
\end{proof}

\appendix

\section{Proofs of Lemmas~\ref{lem:lower}--\ref{lem:ir}}\label{app:three}

We use the conventions of Section~\ref{sec:conv}. In each proof a rational $\gamma>0$ is given and we must produce $\eta$, a verifier $\cV$ and $t_0$ as in Definition~\ref{def:real}.

\begin{proof}[Proof of Lemma~\ref{lem:lower}]
Suppose that $(\sigma,\tau)$ is realizable and $\tau<u+v+s$. Fix a rational $\gamma$ with $0<\gamma\le(u+v+s-\tau)/3$ and take $\eta$, $\cV$, $t_0$ from Definition~\ref{def:real}. For large $t$ let $U=\lceil t^u\rceil$, $V=\lceil t^v\rceil$, $w=\lceil(s+1)\log t\rceil+4$ and $D=\max(1,\lfloor t^s/(8w)\rfloor)$. Let all strings and the seed be empty, and let $P$ be the program: for $i=1,\dots,R_1$, with the counter $i$ in $R_2$, if $R_{i+2}\ne1$ then halt with $R_0=0$; finally halt with $R_0=1$. Let every $C_{j,k}$ have $R_1=D$, $R_3=\dots=R_{D+2}=1$ and all other registers $0$. The word length is admissible, at most $t^\eta$, and addresses the registers used, as $2^w\ge16t^{s+1}$. The size of $C_{j,k}$ is $w(2D+3)\le t^s/4+5w$. Each computation takes $O(D)\le t^{a+\eta}$ steps, because $s\le a$; it makes $O(1)$ more registers nonzero (the counter and a few scratch registers), so its space is at most $t^s/4+O(w)\le t^{s+\eta}$; and it reads nothing. So this is a good $(\sigma,t,\eta)$-instance $I_1$, and $\cV$ has an accepting run on $\enc{I_1}0^{\lceil t^\gamma\rceil}$ of at most $t^{\tau+\gamma}$ steps, which reads at most $t^{\tau+\gamma}$ bits of its input. The encoding has $UVD\ge t^{u+v+s}/(16w)$ content fields of registers $R_3,\dots,R_{D+2}$, and $t^{\tau+\gamma}\le t^{u+v+s-2\gamma}<t^{u+v+s}/(16w)$ for large $t$. So the run reads no bit of the content field of some such register of some $C_{j,k}$. Change that content from $1$ to $3$. The result is a $(\sigma,t,\eta)$-instance $I_2$ whose encoding has the same length and which is not good, since $\chi_{j,k}$ now halts with $R_0=0$. The same nondeterministic choices give a run on $\enc{I_2}0^{\lceil t^\gamma\rceil}$ that reads the same bits and accepts, a contradiction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:exec}]
Let $\eta=\gamma/C_1$ and fix a rational $r\in[a+\eta,a+2\eta]$. On the input $\enc I0^{\lceil t^\gamma\rceil}$, $\cV$ treats the pairs $(j,k)\in[U]\times[V]$ in turn. It simulates $\chi_{j,k}$ for at most $\lceil t^r\rceil$ steps. At an instruction $\HID\ i\ j'$ with a nonempty seed it guesses a number $y$ of $w$ bits, rejects if $y\ge p$, stores the pair $(R_{j'}\bmod p,\,y)$ with $R_{j'}$ taken before the write, and sets $R_i\leftarrow y$; with the empty seed it sets $R_i\leftarrow0$. It rejects if $\chi_{j,k}$ has not halted after $\lceil t^r\rceil$ steps or halts without accepting. After all pairs $(j,k)$, if there is a stored pair, it computes $f_\vartheta$ at the first entries of all stored pairs by Lemma~\ref{lem:mp} and rejects if a stored answer differs from the computed value. Otherwise it accepts.

In a run in which every guess is the true value, the simulation is faithful, and by (P1) no computation is cut off, as $t^{a+\eta}\le\lceil t^r\rceil$; such a run accepts exactly when $I$ is good. A run with a wrong guess rejects, at the latest in the final check. So some run accepts if and only if $I$ is good.

The number of stored pairs is $e\le UV\lceil t^r\rceil\le2t^{u+v+a+4\eta}$, and the seed length is at most $t^{s+\eta}\le t^{a+\eta}$, because $s\le a$ for a state. The simulation takes $UV\lceil t^r\rceil\,t^{O(\eta)}$ steps, reading the start configurations takes $UV\,t^{s+\eta}\,t^{O(\eta)}$ steps, and by Lemma~\ref{lem:mp} the final check takes $(e+t^{a+\eta})\,t^{O(\eta)}$ steps, each operation of $\Z/p\Z$ and each move of an element costing $\poly(w)$ steps. Every run therefore halts within $t^{u+v+a+O(\eta)}\le t^{\tau+\gamma}$ steps for large $t$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sub}]
Apply the realizability of $(\sigma',\tau)$ with $\gamma/2$ to get $\eta'$, $\cV'$ and $t_0'$, and let $\eta=\min(\eta',\gamma)/C_1$. Fix rationals $r_a\in[a+\eta,a+2\eta]$, $r_\omega\in[\max(0,\omega-\eta),\omega]$, $r_s\in[s+\eta,s+2\eta]$ and $r_\rho\in[\rho-2\eta,\rho-\eta]$, and put
\[
\Lambda=\lceil t^{r_\omega}\rceil,\qquad\ell=\bigl\lceil\lceil t^{r_a}\rceil/\Lambda\bigr\rceil,\qquad Z=\lceil t^{r_s}\rceil,\qquad W=\max(1,\lfloor t^{r_\rho}\rfloor).
\]
An \emph{extended configuration} is a configuration of $P$ or one of two markers $\bot_1$, $\bot_0$, which stand for `halted and accepted' and `halted and did not accept'.

\emph{Pieces.} Let $P^{\mathrm{sub}}$ be the following transformed program (Section~\ref{sec:conv}). Its start configuration holds an extended configuration $E$ in the $P$-part, a target extended configuration $E^+$ or the flag `last', and the numbers $\ell$, $Z$, $W$. If $E$ is a marker, the result is $E$. Otherwise it runs $P$ from $E$ for $\ell$ steps, or until $P$ halts, in which case the result is the marker for the outcome; else the result is the configuration reached. During the run it applies two monitors. It tracks the number of nonzero registers of $P$, starting from the number for $E$, which its start configuration also holds, and halts rejecting if the configuration of $P$ has size more than $Z$. It cuts the steps of $P$ into aligned windows of $W$ steps, counted from the start of the piece, keeps the set of distinct string positions read in the current window, empties the set at the end of the window, and halts rejecting if the set would get more than $Z$ elements. At the end it accepts if and only if the result equals $E^+$ (a configuration equals $E^+$ when it has as many nonzero registers as $E^+$ and agrees with $E^+$ at every register that $E^+$ lists) or, with the flag `last', equals $\bot_1$.

\emph{The verifier.} For each $(j,k)$, $\cV$ guesses strings $E_{j,k,1},\dots,E_{j,k,\Lambda-1}$ and rejects unless each encodes an extended configuration of $P$ of size at most $Z$ (a valid tag, an instruction number below $|P|$, increasing addresses, contents below $2^w$); it puts $E_{j,k,0}=C_{j,k}$. Piece $(j,k,i)$, for $i\in[\Lambda]$, is the computation with program $P^{\mathrm{sub}}$, string $x_j$, seed $\vartheta$ and the data $(E_{j,k,i},E_{j,k,i+1})$, or $(E_{j,k,\Lambda-1},\text{last})$ for $i=\Lambda-1$. Let $I'$ consist of the $U$ strings and these $V\Lambda$ computations per string. $\cV$ runs $\cV'$ on $\enc{I'}0^{\lceil t^{\gamma/2}\rceil}$, computing each bit on demand from $\enc I$ and the guesses, and accepts if and only if $\cV'$ does.

\emph{$I'$ is a $(\sigma',t,\eta')$-instance for every guess, for large $t$.} We have $V\Lambda\le2t^{v+\eta+\omega}\le t^{v+\omega+\eta'}$, the strings and the seed are unchanged, and $P^{\mathrm{sub}}$ has $O(|P|)+O(1)\le t^{\eta'}$ instructions and the word length $\hat w=w+O(\log t)\le t^{\eta'}$. The start configurations hold two extended configurations of size at most $Z$ and three numbers, so their size is $O((\hat w/w)Z)\le t^{s+O(\eta)}\le t^{s+\eta'}$. (P1): $\Lambda\ge t^{\omega-\eta}$, so $\ell\le2t^{a+2\eta}/t^{\omega-\eta}+1\le3t^{a-\omega+3\eta}$; a piece makes $\ell\,\polylog(t)$ steps for the run of $P$ with its monitors and $O(Z)\,\polylog(t)$ steps for the final comparison, and emptying the sets costs $\polylog(t)$ steps for each insertion, in total at most $t^{a-\omega+O(\eta)}\le t^{(a-\omega)+\eta'}$, where $s\le a-\omega$ was used for the second term. (P2): by the space monitor, the configurations have size $O(\hat wZ)\le t^{s+O(\eta)}\le t^{s+\eta'}$, which includes the stored target and the set of at most $Z$ positions. (P3): write $\rho'=\min(\rho,a-\omega)$. If $\rho'<\eta'$, a set of at most $t^{\rho'-\eta'}<1$ steps is empty. If $\rho'\ge\eta'$, then $r_\rho\ge\rho'-2\eta$ and $\eta'\ge C_1\eta$ give $W\ge t^{\rho'-2\eta}-1\ge t^{\rho'-\eta'}+1$ for large $t$. A set of at most $t^{\rho'-\eta'}$ consecutive steps of a piece meets at most $t^{\rho'-\eta'}+1\le W$ consecutive steps of $P$, since each step of $P$ takes at least one step of the piece; these lie in at most two aligned windows, and by the window monitor at most $2Z\le t^{s+\eta'}$ distinct positions are read.

\emph{Correctness.} Let $I$ be good, and let $\cV$ guess for $E_{j,k,i}$ the true extended configuration of $\chi_{j,k}$ after $i\ell$ steps. Since $\Lambda\ell\ge\lceil t^{r_a}\rceil\ge t^{a+\eta}$, the computation has halted, and accepted, by the end of the last piece. The monitors do not fire: the true space is at most $t^{s+\eta}\le Z$ by (P2), and a window of $W$ true steps reads at most $Z$ distinct positions, by (P3) if $W\le t^{\rho-\eta}$ and because $W=1$ otherwise. So all pieces accept, $I'$ is good, $\cV'$ accepts and $\cV$ accepts. Conversely, if $\cV$ accepts, then $\cV'$ accepted, so the instance $I'$ is good. By induction on $i$, $E_{j,k,i}$ is the true extended configuration of $\chi_{j,k}$ after $i\ell$ steps: piece $i-1$ accepted, so it ran $P$ from the true $E_{j,k,i-1}$ for $\ell$ steps without a monitor firing and reached $E_{j,k,i}$. The last piece accepted, so $\chi_{j,k}$ halts accepting. Hence $I$ is good.

\emph{Time.} The guesses take $UV\Lambda Z\,t^{O(\eta)}\le t^{u+v+\omega+s+O(\eta)}$ steps. By Lemma~\ref{lem:lower} for $\sigma'$, in which $s\le a-\omega$, we have $\tau\ge u+v+\omega+s$, so this is at most $t^{\tau+\gamma/4}$. Running $\cV'$ takes $t^{\tau+\gamma/2}\polylog(t)$ steps. Every run of $\cV$ halts within $t^{\tau+\gamma}$ steps for large $t$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ir}]
Apply the realizability of $(\sigma',\tau)$ with $\gamma/2$ to get $\eta'$ and $\cV'$, let $\eta=\min(\eta',\gamma)/C_1$, and fix a rational $r\in[s+4\eta,s+5\eta]$. For each $(j,k)$, $\cV$ guesses a list $\Pi_{j,k}$ of at most $\lceil t^r\rceil$ pairs $(i,\beta)$ with $i<|x_j|$ and $\beta\in\{0,1\}$, and rejects unless $\beta$ is bit $i$ of $x_j$ for every pair. The new instance $I'$ has the $UV$ strings $x'_{j,k}$ that encode $|x_j|$ and $\Pi_{j,k}$ with entries of fixed width $O(\log t)$, and one computation per string, with the start configuration $C_{j,k}$, the seed $\vartheta$ and the transformed program $P^{\mathrm{rem}}$ of Section~\ref{sec:conv}, which runs $P$ and replaces a read with argument $i$ as follows: if $i\ge|x_j|$ the answer is $2$; otherwise it looks for $i$ in the list by binary search, as if the list were sorted, answers $\beta$ if it finds an entry $(i,\beta)$, and halts rejecting if it finds none. $\cV$ runs $\cV'$ on $\enc{I'}0^{\lceil t^{\gamma/2}\rceil}$, computing bits on demand, and accepts if and only if $\cV'$ does.

\emph{$I'$ is a $(\sigma',t,\eta')$-instance for every guess.} It has $UV\le t^{u+v+2\eta}\le t^{(u+v)+\eta'}$ strings, of length $O(t^{r}\log t)\le t^{s+\eta'}$. Every answer that $P^{\mathrm{rem}}$ gives to $P$ is a true bit of $x_j$, because every entry was checked. So the run of $P^{\mathrm{rem}}$ follows the run of $\chi_{j,k}$, with $\polylog(t)$ steps for each step, up to the end or up to a search that fails. This gives (P1) and (P2), with the factor $\hat w/w$ in the sizes. (P3) holds because the string has at most $t^{s+\eta'}$ positions in all.

\emph{Correctness.} We bound the number of distinct positions that the run of $\chi_{j,k}$ reads. It has at most $t^{a+\eta}$ steps. If $a<\eta$, this is less than $t^{2\eta}$. If $a\ge\eta$, cut the run into intervals of $\lfloor t^{a-\eta}\rfloor\ge1$ steps; there are at most $2t^{2\eta}+1$ of them, and since $\rho=a$, each reads at most $t^{s+\eta}$ distinct positions by (P3). In both cases the run reads at most $3t^{s+3\eta}\le\lceil t^r\rceil$ distinct positions for large $t$. If $I$ is good, let $\cV$ guess the sorted list of these positions with their bits; then every search succeeds, every computation of $I'$ follows the whole run of $\chi_{j,k}$ and accepts, and $\cV$ accepts. If $\cV$ accepts, then $I'$ is good; an accepting computation of $I'$ had no failed search, so it followed the whole run of $\chi_{j,k}$ with true answers, and $\chi_{j,k}$ accepts.

\emph{Time.} Guessing and checking the lists takes $UV\lceil t^r\rceil\,\polylog(t)\le t^{u+v+s+O(\eta)}$ steps, and $\tau\ge u+v+s$ by Lemma~\ref{lem:lower} for $\sigma'$. With the run of $\cV'$, every run of $\cV$ halts within $t^{\tau+\gamma}$ steps for large $t$.
\end{proof}

\section{Proof of Lemma~\ref{lem:slow}}\label{app:slow}

\emph{Plan.} We define a language $\cQ\in\NTIME(n)$ whose inputs are padded copies of \emph{group strings}, each listing several computations of an instance of the first premise; an input is in $\cQ$ when one of these computations does not accept, which a nondeterministic machine checks with the verifier of the first premise. By $\hyp$ a deterministic RAM $M$ decides $\cQ$ in time $n^c$ and space $n^\eps$ (the Claim says what $M$ computes). The pairs $(j,k)$ of a $(\sigma,t,\eta)$-instance are cut into groups; the new instance $I_2$ of the second premise has one string per group and one computation on it, which runs $M$ on the padded group string with its bits hidden at the places given by a guessed seed and counts the hidden bits that $M$ finds. Lemma~\ref{lem:hash} shows that a good seed exists, so $I$ is good exactly when $I_2$ is good for some guessed seed.

Assume $\hyp$ and let a rational $\gamma>0$ be given.

\emph{Parameters.} Apply the realizability of $(\sigma_2,\tau)$ with $\gamma/2$ to get $\eta_2$, $\cV_2$ and $t_2$. Choose a rational $\gamma_1$ with $0<\gamma_1\le\min(\gamma,\eta_2/c,1)/C_1$. Apply the realizability of $(\sigma_1,\tau_1)$ with $\gamma_1$ to get $\eta_1$, $\cV_1$ and $t_1$, and let $\eta=\min(\eta_1,\gamma_1)/C_1$. Fix rationals
\[
q_1\in[\tau_1+2\gamma_1,\tau_1+3\gamma_1],\qquad r_L\in[L+5\eta,L+6\eta],\qquad r_u\in[\max(0,u_1-\eta),u_1],
\]
and a rational $\eps_1\in[\eps,\eps+\gamma_1/(\tau_1+1)]$ with $\eps_1<1$. For every integer $N'\le3t^{q_1}$,
\begin{equation}\label{eq:Neps}
(N')^{\eps_1}\le3\,t^{(\tau_1+3\gamma_1)(\eps+\gamma_1/(\tau_1+1))}\le3\,t^{\eps\tau_1+5\gamma_1},
\end{equation}
because $\eps<1$, $\tau_1/(\tau_1+1)<1$ and $3\gamma_1\le1$.

\emph{The language $\cQ$.} A \emph{group string} is a self-delimiting encoding, followed by zero or more zeros, of: an integer $t\ge2$, a word length $w$, a seeded program $P$, a seed $\vartheta$, strings $z_1,\dots,z_\alpha$, and \emph{units} $(\iota_r,C_r)$ for $r=1,\dots,\theta$, where $\iota_r\in\{1,\dots,\alpha\}$ and $C_r$ is a configuration. Let $P^\neg$ be the transformed program (Section~\ref{sec:conv}) that runs $P$ and, when $P$ halts, halts with $R_0=1$ if $P$ did not accept and with $R_0=0$ if $P$ accepted. Unit $r$ determines the tuple $J_r$ with $U=V=1$, the program $P^\neg$ with its word length, the seed $\vartheta$, the string $z_{\iota_r}$ and the start configuration $C_r$. A nondeterministic RAM $\cN$ works as follows on an input $Y$ of length $n$.
\begin{enumerate}[1.,itemsep=0pt,topsep=2pt]
\item It reads a self-delimiting header $H$ at the start of $Y$ that encodes two integers $m,B\ge1$ (every bit doubled, then $01$), and rejects unless $n=|H|+mB$.
\item It computes $X\in\{0,1\}^m$, where $X_i$ is the OR of block $i$ of $Y$, and rejects unless $X$ is a group string.
\item It guesses $r\in\{1,\dots,\theta\}$. It rejects if $(|t|-1)\gamma_1>\log n+1$, where $|t|$ is the number of binary digits of $t$, or if $|\enc{J_r}|+\lceil t^{\gamma_1}\rceil>n$. Otherwise it writes $\enc{J_r}$ and runs $\cV_1$ on $\enc{J_r}0^{\lceil t^{\gamma_1}\rceil}$ for at most $n$ steps, with a constant factor in time (Section~\ref{sec:conv}), and accepts exactly when $\cV_1$ accepts within these $n$ steps.
\end{enumerate}
The whole of $\cN$ runs under a clock of $c_0n$ steps, for a constant $c_0$ fixed below, and rejects when the clock runs out. The first test of step~3 keeps the computation of $\lceil t^{\gamma_1}\rceil$ within $\polylog(n)$ steps, and it rejects only inputs that the second test would reject, since $t^{\gamma_1}\ge2^{(|t|-1)\gamma_1}$. So every run of $\cN$ halts within $O(n)$ steps, and the language $\cQ$ accepted by $\cN$ is in $\NTIME(n)$. By $\hyp$ there are a deterministic RAM $M$ with machine constant $\kappa_M$ and an integer $c_M\ge1$ such that $M$ decides $\cQ$ in time $c_Mn^c$ and space $c_Mn^\eps$ on inputs of length $n\ge1$.

\emph{Claim.} Let $t$ be large and let $X$ be a group string with this $t$, of length $m\le t^{L+6\eta}+1$, all of whose units give $(\sigma_1,t,\eta_1)$-instances $J_r$. Let $Y$ be a string of length $n=|H|+mB$ with $t^{q_1}\le n\le3t^{q_1}$ whose header $H$ encodes $(m,B)$ and in which the OR of block $i$ is $X_i$ for every $i\in[m]$. Then $M$ accepts $Y$ if and only if for some $r$ the computation $(P,w,C_r,z_{\iota_r},\vartheta)$ does not accept.

\emph{Proof of the claim.} Parsing $X$ takes $m\,\polylog(t)$ steps and computing $X$ takes $O(n)$ steps; as $m\,\polylog(t)\le t^{L+7\eta}\le t^{q_1}\le n$, the constant $c_0$ can be fixed so that the clock does not run out on such inputs. The tests of step~3 pass: $(|t|-1)\gamma_1\le\gamma_1\log t\le\log n$, and $|\enc{J_r}|+\lceil t^{\gamma_1}\rceil\le m\,\polylog(t)+t^{\gamma_1}+1\le t^{q_1}\le n$, because $q_1\ge L+2\gamma_1$ and $6\eta<\gamma_1$ (the fields of $\enc{J_r}$ are fields of $X$, rewritten with the word length of $P^\neg$). Every run of $\cV_1$ on $\enc{J_r}0^{\lceil t^{\gamma_1}\rceil}$ halts within $t^{\tau_1+\gamma_1}<n$ steps, so it is not cut off. Hence $Y\in\cQ$ if and only if for some $r$ some run of $\cV_1$ accepts, that is, $J_r$ is good, that is, the computation of $P^\neg$ accepts. By (P1) for $J_r$ that computation halts, so it accepts if and only if the computation of $P$ from $C_r$ on $z_{\iota_r}$ does not accept. Finally $M$ decides $\cQ$. This proves the claim.

\emph{Groups.} Let $t$ be large and let $I$ be a $(\sigma,t,\eta)$-instance. Order the pairs $(j,k)\in[U]\times[V]$ lexicographically as $0,\dots,UV-1$, and let
\[
G=\min(\lfloor t^{r_u}\rfloor,UV),\qquad\Theta=\lceil UV/G\rceil.
\]
Group $g\in[G]$ consists of the pairs with numbers $g\Theta,\dots,g\Theta+\Theta-1$, where a number that is at least $UV$ is replaced by $UV-1$. Since $G\Theta\ge UV$, every pair lies in a group. The group string $X_g$ contains $t$, $w$, $P$, $\vartheta$, the strings $x_j$ of the pairs in the group, and a unit $(\iota,C_{j,k})$ for each of its pairs, with all fields of the widths of the slots of $\enc I$; so each bit of $X_g$ is computed from $\enc I$ in $\polylog(t)$ steps. We pad $X_g$ with zeros to the length $m=\lceil t^{r_L}\rceil$, which is possible by the following count.

\emph{Sizes.} The pairs of a group are consecutive and each string has $V$ pairs, so a group has at most $U/G+2$ strings. If $G=\lfloor t^{r_u}\rfloor$, then $G\ge t^{u_1-\eta}/2$ and $U/G\le2t^{u-u_1+2\eta}$; if $G=UV$, then $U/G\le1$. So the strings of a group take at most $(2t^{\max(u-u_1,0)+2\eta}+3)(t^{b+\eta}+O(\log t))\le6t^{L+3\eta}$ bits, by $b\le L$ and $u-u_1+b\le L$. By the same two cases, $\Theta\le2t^{\max(u+v-u_1,0)+3\eta}+1$, and the units take at most $\Theta(t^{s+\eta}+O(\log t))\le4t^{L+4\eta}$ bits, by $s\le L$ and $u+v-u_1+s\le L$. The program and the seed take at most $t^{s+3\eta}\le t^{L+3\eta}$ bits. Hence $|X_g|\le t^{L+5\eta}\le m\le t^{L+6\eta}+1$ for large $t$. Each unit of $X_g$ gives a $(\sigma_1,t,\eta_1)$-instance $J_r$: its computation runs $P$ from $C_{j,k}$ on $x_j$ with at most two steps for each step of $P$ and $O(1)$ further steps, $O(1)$ further instructions and the word length $w+O(\log t)$, and $\eta_1\ge C_1\eta$.

Let $B=\lceil t^{q_1}/m\rceil$, let $H$ be the header that encodes $(m,B)$, and let $N=|H|+mB$. Then $B\ge1$ and $t^{q_1}\le N\le3t^{q_1}$ for large $t$. Let
\[
K=4c_M\lceil N^{\eps_1}\rceil+\lceil\log(|M|+1)\rceil+1,\qquad S=K+1,\qquad T=\lfloor SB/44\rfloor,\qquad p_0=\max(m,B),
\]
where $|M|$ is the number of instructions of $M$, and let $\cC$ be the set of the configurations of $M$ on inputs of length $N$ whose nonzero registers, listed as pairs written in binary, take at most $c_MN^\eps$ bits. Then $|\cC|\le2^K$: writing every bit of every address and content twice and $01$ after each number encodes the list injectively by a binary string of length at most $4c_MN^\eps$, there are fewer than $2^{4c_MN^\eps+1}$ such strings, and there are at most $|M|$ instruction numbers.

\emph{The verifier, case $L>\eps\tau_1$.} $\cV$ guesses an integer $p\in[p_0,2p_0]$, whose primality it does not check, and integers $a_0,\dots,a_{S-1}\in[p]$. Let $\vartheta_2=(p;a_0,\dots,a_{S-1})$ and $\hat h(i)=f_{\vartheta_2}(i)\bmod B$; this is a map $[m]\to[B]$ for every guess. For each group $g$, let $\chi'_g$ be the computation with the string $X_g$, the seed $\vartheta_2$, the word length $w_2=\kappa_M\lceil\log(N+2)\rceil+4\lceil\log(N+2p_0+2)\rceil$, the following program $M'$, and a start configuration that holds $N$, $H$, $m$, $B$, $S$, $T$ and the initial configuration of $M$. The program $M'$ is a transformed program as in Section~\ref{sec:conv}, except that it keeps register $R_i$ of $M$ in its register $R_{2i+1}$ and its own data in registers with even addresses, so that it is one program for all $t$; it computes $w_M=\kappa_M\lceil\log(N+2)\rceil$ and the mask $2^{w_M}-1$ from $N$ once, and $w_2>w_M+1$ leaves room for the doubled addresses. It runs $M$ on the input $Y_{\hat h}(X_g)$ of Section~\ref{sec:hash} and answers a read of $M$ at a position $\pi$ as follows. If $\pi<|H|$, the answer is bit $\pi$ of $H$; if $\pi\ge N$, it is $2$. Otherwise let $i=\lfloor(\pi-|H|)/B\rfloor$ and $o=(\pi-|H|)\bmod B$, and let $M'$ obtain $f_{\vartheta_2}(i)$ by a $\HID$ instruction. If $o\ne f_{\vartheta_2}(i)\bmod B$, the answer is $0$. If $o=f_{\vartheta_2}(i)\bmod B$, then $M'$ inserts $i$ into a set $\mathcal{A}$, its \emph{cache}, unless it is there; if the cache now has $S$ elements, $M'$ halts rejecting; otherwise $M'$ reads bit $i$ of its string $X_g$ and answers with it. $M'$ counts the steps of $M$ and empties the cache after every $T$ of them. When $M$ halts, $M'$ halts with $R_0=1$ if $M$ rejected and with $R_0=0$ if $M$ accepted. The hidden positions of $Y_{\hat h}(X_g)$ are exactly the positions $|H|+iB+\hat h(i)$, so every answer is the bit of $Y_{\hat h}(X_g)$ at $\pi$: as long as $M'$ does not halt because of the cache, it runs $M$ on $Y_{\hat h}(X_g)$ faithfully.

\emph{The verifier, case $L\le\eps\tau_1$.} The seed $\vartheta_2$ is empty, $\hat h=0$, and $M'$ answers a read at a position $|H|+iB$ with bit $i$ of $X_g$ and every other read in a block with $0$; there is no cache.

In both cases let $I_2$ consist of the $G$ strings $X_g$, one computation $\chi'_g$ on each, and the seed $\vartheta_2$. $\cV$ runs $\cV_2$ on $\enc{I_2}0^{\lceil t^{\gamma/2}\rceil}$, computing each bit on demand from $\enc I$ and the guessed seed, and accepts if and only if $\cV_2$ does.

\emph{$I_2$ is a $(\sigma_2,t,\eta_2)$-instance for every guess, for large $t$.} There are $G\le t^{u_1}$ strings of length $m\le t^{L+\eta_2}$ and one computation per string. $M'$ is a fixed program and $w_2=O(\log t)$ is admissible. By~\eqref{eq:Neps}, the seed length is $0$ in the case $L\le\eps\tau_1$ and $S\le4c_M(3t^{\eps\tau_1+5\gamma_1}+1)+O(1)\le t^{\eps\tau_1+6\gamma_1}\le t^{\eps\tau_1+\eta_2}$, and $p\le2p_0<2^{w_2}$. The start configuration has $O(\log t)$ bits.

(P1): $M$ halts within $c_MN^c$ steps on every input of length $N$. A step of $M$ costs $\polylog(t)$ steps of $M'$, and emptying the cache costs $\polylog(t)$ steps for each insertion made. So $\chi'_g$ halts within $c_M(3t^{q_1})^c\polylog(t)\le t^{c\tau_1+4c\gamma_1}\le t^{c\tau_1+\eta_2}$ steps.

(P2): Until $M'$ halts, $M$ runs on an input of length $N$, so its configuration is in $\cC$ and has size at most $w_2(1+c_MN^\eps)$ in the measure of Section~\ref{sec:sound}. The cache has at most $S$ elements of $O(w_2)$ bits, and the remaining data take $O(w_2+|H|)$ bits. With~\eqref{eq:Neps} the space of $\chi'_g$ is at most $t^{\eps\tau_1+5\gamma_1}\polylog(t)\le t^{\eps\tau_1+\eta_2}$.

(P3), case $L>\eps\tau_1$. The cache is emptied at the ends of the aligned windows of $T$ steps of $M$, so the cache bounds the hidden bits found in each aligned window, and an arbitrary stretch of steps is covered by two aligned windows. In detail: $M'$ reads a bit of $X_g$ only when its position is in the cache. So during an aligned window of $T$ steps of $M$ fewer than $S$ distinct positions of $X_g$ are read. A set of at most $T$ consecutive steps of $M'$ meets at most $T$ steps of $M$, which lie in at most two aligned windows, so it reads fewer than $2S\le t^{\eps\tau_1+\eta_2}$ distinct positions. It remains to see that $T\ge t^{\rbar(L,\tau_1)-\eta_2}$. We have $S\ge N^{\eps_1}\ge N^{\eps}\ge t^{\eps\tau_1}$ and $B\ge t^{q_1}/m\ge t^{\tau_1+2\gamma_1}/(t^{L+6\eta}+1)\ge t^{\tau_1-L}$, as $6\eta<2\gamma_1$. In this case $\tau_1\ge L>\eps\tau_1\ge0$, so $\tau_1-L+\eps\tau_1>0$ and $T\ge t^{\tau_1-L+\eps\tau_1}/44-1\ge t^{\tau_1-L+\eps\tau_1-\eta_2}$ for large $t$; and $\rbar(L,\tau_1)=\min(c\tau_1,\tau_1-L+\eps\tau_1)\le\tau_1-L+\eps\tau_1$.

(P3), case $L\le\eps\tau_1$: the whole string has $m\le t^{L+6\eta}+1\le t^{\eps\tau_1+\eta_2}$ positions.

\emph{If $I$ is good, some run of $\cV$ accepts.} Let $L>\eps\tau_1$. Take a prime $p\in[p_0,2p_0]$, which exists by Bertrand's postulate. Lemma~\ref{lem:hash} applies to $M$, $H$, $m$, $B$, $\cC$, $K$, $S=K+1$ and $T$, because $p\ge\max(m,B)$ and $44\,T\le SB$; so for some coefficients $a_0,\dots,a_{S-1}$ the map $\hat h$ is good. Let $\cV$ guess this $p$ and these coefficients, and fix a group $g$. The configuration of $M$ at the start of each aligned window is in $\cC$. As $\hat h$ is good, $M$ reads fewer than $S$ distinct hidden positions in each window, the cache never has $S$ elements, and $\chi'_g$ runs $M$ on $Y=Y_{\hat h}(X_g)$ faithfully to the end. In the case $L\le\eps\tau_1$ this holds without a cache. The string $Y$ has the header $H$ and length $N$ with $t^{q_1}\le N\le3t^{q_1}$, the OR of its block $i$ is bit $i$ of $X_g$, and $X_g$ is a group string of length $m\le t^{L+6\eta}+1$ whose units give $(\sigma_1,t,\eta_1)$-instances. All computations $\chi_{j,k}$ of the units of $X_g$ accept, because $I$ is good. By the claim $M$ rejects $Y$, so $\chi'_g$ accepts. Hence $I_2$ is good, $\cV_2$ has an accepting run and so has $\cV$.

\emph{If some run of $\cV$ accepts, $I$ is good.} In such a run $\cV_2$ accepted, so the instance $I_2$ defined by the guessed seed is good: every $\chi'_g$ accepts. An accepting $\chi'_g$ did not halt because of the cache, so it ran $M$ on $Y_{\hat h}(X_g)$ faithfully, whether or not $p$ is prime, and $M$ rejected this string. By the claim, every computation $\chi_{j,k}$ of a unit of $X_g$ accepts. Every pair $(j,k)$ lies in a group, so $I$ is good.

\emph{Time.} Computing the parameters takes $\polylog(t)$ steps. Guessing the seed takes $O(Sw_2)\le t^{\eps\tau_1+6\gamma_1}$ steps. The tuple $\sigma_2$ has $\eps\tau_1\le c\tau_1$, so Lemma~\ref{lem:lower} gives $\tau\ge u_1+\eps\tau_1\ge\eps\tau_1$, and $6\gamma_1<\gamma/2$; so the guess takes at most $t^{\tau+\gamma/2}$ steps. Running $\cV_2$ takes $t^{\tau+\gamma/2}\polylog(t)$ steps. Every run of $\cV$ halts within $t^{\tau+\gamma}$ steps for large $t$. The machines $\cN$, $M$, $M'$ and all constants depend on $\sigma$, $u_1$, $L$, $\tau_1$, $\tau$ and $\gamma$ only, so $\cV$ is one nondeterministic RAM, and $(\sigma,\tau)$ is realizable. \qed

\section{Proof of Lemma~\ref{lem:mp}}\label{app:mp}

All polynomials have coefficients in the ring $\Z/p\Z$, and an \emph{operation} is an addition, subtraction or multiplication in this ring. By~\cite{CK91}, two polynomials of degree less than $k$ can be multiplied with $\mu(k)=O(k\log(k+1)\log\log(k+2))$ operations.

\emph{Inverses of power series.} Let $g$ be a polynomial with constant term $1$ and let $k$ be a power of two. Put $g_0=1$ and $g_{i+1}=g_i(2-gg_i)\bmod y^{2^{i+1}}$. Then $1-gg_{i+1}\equiv(1-gg_i)^2\pmod{y^{2^{i+1}}}$, so by induction $gg_i\equiv1\pmod{y^{2^i}}$. Thus a polynomial $\tilde g$ with $g\tilde g\equiv1\pmod{y^k}$ is computed with $O(\mu(k))$ operations.

\emph{Division.} Let $g$ be a monic polynomial of degree $k$, a power of two, and let $f$ have degree less than $2k$. For a polynomial $F$ and an integer $j$ that is at least the degree of $F$, write $\mathrm{rev}_j(F)(y)=y^jF(1/y)$. Then $\mathrm{rev}_k(g)$ has constant term $1$. Let $\tilde g$ be its inverse modulo $y^k$, let $Q$ be the polynomial of degree less than $k$ with $Q\equiv\mathrm{rev}_{2k-1}(f)\,\tilde g\pmod{y^k}$, and let $q=\mathrm{rev}_{k-1}(Q)$ and $r=f-qg$. Then $\mathrm{rev}_{2k-1}(f)-Q\,\mathrm{rev}_k(g)=\mathrm{rev}_{2k-1}(f-qg)$ is divisible by $y^k$, which says that $r$ has degree less than $k$. So $f=qg+r$ with a remainder $r$ of degree less than $k$ is computed with $O(\mu(k))$ operations.

\emph{One batch.} Let $k$ be the least power of two with $k\ge d$, and consider $k$ points $x_1,\dots,x_k$. Form the binary tree with the leaves $y-x_1,\dots,y-x_k$ in which every inner node is the product of its two children; computing all its polynomials takes $O(\mu(k)\log(2k))$ operations. Put $r_{\mathrm{root}}=f$, where $f=\sum_{j<d}a_jy^j$ has degree less than $k$, and for each other node $\nu$ with polynomial $g_\nu$ and parent $\nu'$ let $r_\nu$ be the remainder of $r_{\nu'}$ modulo $g_\nu$; the degree of $r_{\nu'}$ is less than twice that of $g_\nu$, so the division above applies. By induction $g_\nu$ divides $f-r_\nu$. At the leaf of $x_i$ this reads $f-r=(y-x_i)\,q$ with a constant $r$, and substituting $x_i$ for $y$, which is a ring homomorphism because the ring is commutative, gives $r=f(x_i)$. The batch costs $O(\mu(k)\log(2k))$ operations.

\emph{All points.} Split $x_1,\dots,x_e$ into $\lceil e/k\rceil$ batches of at most $k$ points, filled up with the point $0$. Since $k<2d$, the total is $O((e/d+1)\,\mu(2d)\log(4d))=O((d+e)\log^2(d+1)\log\log(d+2))$ operations, which is $O((d+e)\log^3(d+e+1))$. The algorithm moves coefficient lists of known lengths, so the number of further steps of a RAM is of the same order. \qed

\section*{Computations}

Theorem~\ref{thm:main} rests on three derivations $\sigma_0\der\tau'$ in the system of Definition~\ref{def:system}, one for each line of the table below; no other numbered statement rests on a computation. The derivations and the programs that verify them are archived with this note at \url{https://doi.org/10.5281/zenodo.25765375}, in the folder \texttt{anc/computations} of the source package, whose file \texttt{README.md} gives the command that reruns the verification.

\begin{center}
\begin{tabular}{cccrrcc}
$\eps$ & $c'$ & $\eps'$ & list & tree & $\tau'$ & $1/c'$\\
\hline
$1/4$ & $15651/10000$ & $100/399$ & $793$ & $61273$ & $0.6336016$ & $0.6389368$\\
$1/2$ & $13461/10000$ & $400/799$ & $933$ & $36789$ & $0.7361069$ & $0.7428868$\\
$3/4$ & $11581/10000$ & $792/1055$ & $698$ & $8389$ & $0.8605130$ & $0.8634832$
\end{tabular}
\end{center}
The first column is the space exponent of Theorem~\ref{thm:main} that the line serves; `list' and `tree' are numbers of nodes, explained below; $\tau'$ is rounded up and $1/c'$ is rounded down to seven places.

\emph{Certificates.} Each derivation is stored as a list of nodes. A node consists of a state, a time, the name of a rule with its parameters ($\omega$ for Subdivision; $u_1$, $L$, $\tau_1$ for Slowdown), and the list positions of its premises, which are earlier in the list. Besides the four rules, a node may apply Lemma~\ref{lem:closure}(ii) or~(iii) to one earlier node, and a node may carry a time larger than the time that its premises give, which is allowed by Lemma~\ref{lem:closure}(i). The last node of each list is $\sigma_0=(0,0,0,1,1,\eps'/c')$ with the time $\tau'$, a rational whose denominator divides $2^{48}$.

\emph{Verification.} One program reads a list and, for every node, recomputes from Definition~\ref{def:system} and Lemma~\ref{lem:closure} the validity of the state, the side conditions of the rule and the premise states that the rule prescribes, compares these with the stored premises, and checks that the time of the node is at least the time given by its premises; it then checks that the node at the position named as the root, the last node in each of the three lists, is $\sigma_0$ and that $\tau'<1/c'$. A second program unfolds a list into a derivation tree that uses the four rules only, by carrying the scalings and shifts down to the leaves as in the proof of Lemma~\ref{lem:closure}(ii),~(iii); the table gives the sizes of these trees. A third program checks such a tree against Definition~\ref{def:system}; it uses Lemma~\ref{lem:closure}(i) only, and its two functions that test a state and compute $\rbar$ are copies of those of the first program. All three lists pass both routes (the check of the list, and the unfolding followed by the check of the tree). All numbers are rationals and all arithmetic is exact; no floating-point number enters a decision, and the decimals in the table are rounded in the direction stated.

\emph{How the derivations were found.} A value iteration in floating point over a grid of states chose the rules and parameters, and a program rebuilt the chosen derivation in exact rational arithmetic. Floating point was used only to plan; the proof uses the lists alone.

Software: Python~3.9.6, standard library only; verifying the three lists by both routes took 291 seconds in the author's run. The three lists, the verification programs, their outputs with SHA-256 checksums, and a file giving the command that reruns the verification are in the folder \texttt{anc/computations} of the source package of this version.

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, programs) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs, programs and text: Claude Opus~5.5 set up the rule system, proved the theorems and wrote the programs, and Claude Fable~5.2 wrote this text, in which the proof of Theorem~\ref{thm:sound} is reorganized. Separate runs of Claude Opus~5.5 and of the OpenAI model gpt-6.2-sol, run through the Codex command-line tool, checked the proofs in the author's working files and verified the derivations with their own programs; the repairs they found are applied here. A Claude Sonnet~5.5 run and gpt-6.2-sol searched the literature. These checks are not peer review.

\end{document}